\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newcommand{\statementname}{Theorem}
\newtheorem*{statement}{\statementname}

\author{Eren Ercan}
\email{eren321@gmail.com}
\date{18 December 2026}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcommand{\jump}[2]{\hyperref[#1]{#2}}

\hypersetup{pdftitle={Two questions per player and undecidability for a polynomial of the tensor product},pdfauthor={Eren Ercan}}
\title[Two questions per player and operator comparison]{Two questions per player and undecidability for a polynomial of the tensor product}
\begin{document}
\begin{abstract}
We encode the correlations of a finite two-player game using two questions per player and finite answer sets. The encoding gives a computable promise gap for the sign of a rational Bell functional. We apply it to a universal operator comparison with two factors, a fixed quadratic on the outputs and a positive univariate polynomial of the tensor product on the input. Validity is undecidable even for polynomials arbitrarily close to the constant one. A rational affine encoding also transfers undecidability of exact membership to fixed two-question scenarios, both for quantum-approximate and for commuting correlations.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\section*{Introduction}
The theorem \(\mathrm{MIP}^*=\mathrm{RE}\) of Ji, Natarajan, Vidick, Wright and Yuen~\cite{MIP} supplies finite games whose entangled values distinguish halting from nonhalting. Here we ask what remains when each of two players can be sent only one bit. Allowing larger answer sets permits a reduction, but simply putting questions into the answers does not work. A player could then learn the other player's question, or the law of the questions could depend on the strategy.

We use incompatible binary tests to certify the question bits. The reduction has to recover a strategy for the original game from an approximately successful strategy for the two-question test. A second encoding gives different products for the required pairs of spectral points. This makes it possible to use one scalar polynomial in one real variable. The number of outcomes and the degree may grow with the input. The fixed-size conclusion concerns exact set membership.

The finite-grid correspondence in~\cite{Bell} allows a joint payoff of the two observations. The restriction to a polynomial of their product is essential to the question treated here.
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.282\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule\textbf{Subject}&\textbf{Result and proof}\\\midrule
Bell values & Two parties, each with two settings, suffice for an undecidable sign problem with a supplied gap (\jump{th:b7}{Theorem~A}).\\
Operator order & For fixed output \(1+(u-2)^2\), validity is undecidable for positive \(h(X\otimes Y)\) with \(h\in\mathbb Q[t]\) (\jump{th:b9}{Theorem~B}).\\
Fixed scenarios & Even at fixed alphabet size, algebraic membership in \(C_{qa}\) and \(C_{qc}\) is undecidable (\jump{th:b296}{Corollary~C}).\\
\bottomrule\end{tabularx}\end{center}

\section{The decision problems}\label{sec:b1}

\renewcommand{\statementname}{Theorem~A}\begin{statement}\phantomsection\label{th:b7}
There is an effective reduction from the halting problem to the sign of the supremal quantum score of a rational Bell array with \emph{two parties, two questions each}, finite answers and uniform independent questions. The reduction supplies a positive rational separation from zero on both sides. The answer alphabets can grow. Quantum value means the supremum in finite-dimensional spatial strategies.
\end{statement}

\renewcommand{\statementname}{Theorem~B}\begin{statement}\phantomsection\label{th:b9}
Fix
\[
 I=[1,3],\qquad J=[1/2,7/2],\qquad f(u)=1+(u-2)^2 .
\]
There is no algorithm which, given a rational univariate polynomial \(h>0\) on \(IJ=[1/2,21/2]\), decides whether
\[
 {\quad f(\Phi(X))\otimes f(\Psi(Y))
       \succeq(\Phi\otimes\Psi)\big(h(X\otimes Y)\big)\quad}       \tag{1}\label{eq:b1}
\]
for all Hermitian \(X,Y\) with spectra in \(I,J\) and all independent unital completely positive maps. Finite matrices suffice. The same decision problem is undecidable for unrestricted spatial inputs and unital positive local maps, with the right side evaluated on the input spectral algebras.

In the reduction we supply a rational \(\delta>0\). In one case every deficit is at least \(\delta I\). In the other a finite compression has a unit vector of deficit at most \(-\delta\). The assertion persists in every prescribed rational uniform neighbourhood of \(h=1\), and with finitely many prescribed derivative bounds about that constant.
\end{statement}

Consequently there is \emph{no computable dimension bound depending on the individual rational input}, even with the promised gap, for witnessing failure. There is no sound, recursively enumerable finite certificate system complete for validity on this promise. The sign of the validity margin is enough to recover the complement of halting. This is a negative answer to the effective scalar-certificate problem. It places no restriction on reformulations with noncomputable parameters or an unbounded universal quantifier.

\par\noindent\textit{Fixed-size consequence.}\enspace
\jump{sec:b8}{Section~8} gives a rational affine encoding of whole correlation sets. For some fixed finite number of answers and two settings per player, membership of real algebraic tables is undecidable for both the closed quantum-approximate set and the commuting-operator set. A single fixed rational grid then has a closed tangent cone with no semialgebraic description over the real algebraic numbers.

\subsection{Dependencies}

The external undecidability input is the two-player game corollary of Ji, Natarajan, Vidick, Wright and Yuen, \(\mathrm{MIP}^*=\mathrm{RE}\)~\cite{MIP}, revised 16 October 2026. It gives an effective finite game with value \(1\) on halting and at most \(1/2\) otherwise. No efficiency bound is needed here. \jump{sec:b2}{Sections~2}--\jump{sec:b4}{4} reduce arbitrary question sets to two questions on each side. \jump{sec:b5}{Sections~5}--\jump{sec:b7}{7} encode the resulting array by one polynomial of the product, including the estimate for measurements with a small nonzero mean.

\section{Certifying all question bits with two settings}\label{sec:b2}

Pad the questions of a finite game to bit strings \(x\in\{0,1\}^m,\ y\in\{0,1\}^n\), adding dummy questions of probability zero if needed. Write \(\pi_{xy}\) for their joint law and \(0\le W_{xyab}\le1\) for the score. Use common finite answer sets by padding with answers mapped to legal ones. All these data can be taken rational. We use \(\beta(c)\) for the supremum of \(\tfrac14\sum_{s,t,a,b} c_{stab}\Pr[a,b\mid s,t]\) in the spatial model.

Introduce \(m+n\) bit positions. The first \(m\) belong to Alice and the rest to Bob. At a position \(i\) the owner reports a sign \(Z_i\) on setting 0 and \(X_i\) on setting 1. The other party reports a sign \(U_i\) on 0 and \(V_i\) on 1. Each player therefore reports a whole sign string on each of just \emph{two} settings. On setting 0 that player also reports an answer to the original game. A minus sign on the owner's setting 0 represents question bit 1.

Use projective measurements on a pure state \(\psi\). This entails no change of values, by local dilation of finitely many POVMs with a common input embedding and purification. Thus signs are reflections, signs on the same local setting commute, and opposite parties commute. The answer projections commute with all local signs on setting 0. No commutation is imposed between the two settings of a single party.

Choose rational positive unit vectors \((c_i,s_i)\) and \((d_i,t_i)\) so that
\[
                      r_i=\frac{c_i t_i}{s_i d_i}
\]
are pairwise distinct. For instance keep \((d_i,t_i)=(3/5,4/5)\) and take distinct rational parameters \(0<v_i<1\) with
\((c_i,s_i)=((1-v_i^2)/(1+v_i^2),2v_i/(1+v_i^2))\).
Put
\[
 L_i=c_iZ_i+s_iX_i,\qquad M_i=d_i Z_i-t_iX_i,
\qquad
 D=\sum_i \left[d_it_i\|(U_i-L_i)\psi\|^2
                 +c_i s_i\|(V_i-M_i)\psi\|^2\right],                  \tag{2}\label{eq:b2}
\]
which is a rational \emph{linear Bell functional}. Indeed the two coefficients of the unobservable anticommutator \(\{Z_i,X_i\}\) cancel. All remaining nonconstant terms are products of opposite-party signs. Marginals and constants can be written with uniform independent questions by the corresponding fixed factors.

The value \(D=0\) is attainable. Use an independent maximally entangled real qubit pair per bit, standard Pauli \(Z,X\) on the owner and the transposes of \(c_i Z+s_i X,\ d_i Z-t_i X\) on the other side. Both settings are simultaneous across the pairs. The answer register can use independent shared entanglement.

\subsection{A convention for errors}

Write \(P\simeq Q\) for \(\|(P-Q)\psi\|\le C\sqrt D\) with a finite, \emph{computable} upper bound \(C\) depending only on the finite rational test. All uses below have this meaning including \(D=0\). Here are explicit rules for computing such bounds. Give a polynomial the sum of absolute values of its word coefficients as a norm bound \(N\), using \(1\) for each reflection. In \eqref{eq:b2} a squared norm weighted by \(w\) gets error constant \(1+1/w\). Errors add, scalar multiples cost the absolute scalar, and left multiplication costs the norm bound. Exact identities cost zero.

Every coarse sign \(R\) has an opposite-party representative \(\widehat R\simeq R\). For \(U,V\) this is \eqref{eq:b2}. For \(Z,X\) invert the two by two system, whose determinant is \(-c_i t_i-s_i d_i\). In particular each representative is a rational linear combination of signs. If \(P\) is local with \(P\simeq0\), then for another sign on that side
\[
 \|P R\psi\|\le
       \big(N(P) C_R+N(\widehat R) C_P\big)\sqrt D.             \tag{3}\label{eq:b3}
\]
This follows by moving \(\widehat R\) past \(P\). Thus local relations hold inside local words, by a finite recursion on the suffix. Relations inside words with both parties may be used by first moving the opposite-party letters to the left. All such rules concern \emph{only the sign algebra}, never the extra answer operators. For a local product \(RS\) its opposite representative on the state is \(\widehat S\widehat R\), with error at most \(N(R)C_S+N(\widehat S)C_R\) in these units. The same rule works for linear combinations. These instructions allow rational constants throughout, without a compactness or dimension assumption.

\section{Why the two lists of measurements separate}\label{sec:b3}

From \(U_i\simeq L_i\), \(U_i^2=I\) and opposite-party commutation we have \(L_i^2\simeq I\), whence
\[
                         \{Z_i,X_i\}\simeq0 .                  \tag{4}\label{eq:b4}
\]
For two different bits of the \emph{same} owner write \(K_{01}=[Z_i,X_j]\), \(K_{10}=[X_i,Z_j]\). The two commuting lists on the opposite side give \([L_i,L_j]\simeq[M_i,M_j]\simeq0\), by reversal of products. Since the \(Z\)'s commute and the \(X\)'s commute, this yields
\[
 c_i s_j K_{01}+s_i c_j K_{10}\simeq0,\qquad
 d_i t_j K_{01}+t_i d_j K_{10}\simeq0.
\]
The determinant is nonzero by \(r_i\ne r_j\). Both commutators vanish to the indicated accuracy.

For bits of \emph{different} owners place all letters on the side owning \(i\). Write \(Z'_j,X'_j\) for the inverse-system representatives of the owner signs of \(j\) on this side. In particular
\(U_j=c_jZ'_j+s_jX'_j,\ V_j=d_j Z'_j-t_jX'_j\) identically. Let \(K_{ab}\) be the commutators of \(Z_i,X_i\) with \(Z'_j,X'_j\) in that order, indexed from zero. Commutation on the two settings here gives the first two equations, and reverse transfer of the two commuting pairs on the opposite side gives the last two,
\[
 \begin{array}{ll}
 c_jK_{00}+s_jK_{01}=0, &d_jK_{10}-t_jK_{11}=0,\\
 c_iK_{00}+s_iK_{10}\simeq0, & d_iK_{01}-t_iK_{11}\simeq0 .
 \end{array}                                                   \tag{5}\label{eq:b5}
\]
Elimination leaves a nonzero coefficient of \(K_{00}\) precisely because \(r_i\ne r_j\). Thus all four commutators are small. This also proves the required relations with the actual \(U_j,V_j\). For two bits both tested on this side, transfer the same-owner relations from the other side, or expand their representatives there. In summary, letters at distinct positions commute up to \eqref{eq:b3} in every fixed coarse word. Equal angles would leave the linear systems singular.

\section{Recovering a genuine strategy for the original game}\label{sec:b4}

Write \(z=(x,y)\). At joint setting \(00\) let \(P_{z,u}\) be the joint projection on owner bits \(z\) and on checker signs \(u=(u_i)\), ignoring the two extra answers. Use \(Z_{i,b}=(I+(-1)^b Z_i)/2\), \(U_{i,e}=(I+eU_i)/2\). All these projections commute exactly. Set \(p_{z,u}=\|P_{z,u}\psi\|^2\).

For a fixed bit suppress the index. We have the vector relation
\[
              Z_1 U_e\psi \simeq
                   \frac{e-c}{s}\, X Z_0 U_e\psi .              \tag{6}\label{eq:b6}
\]
Here and below \(\simeq\) between vectors has the same error convention. In fact
\(e Z_0U_e\psi=Z_0U_e U\psi\simeq c Z_0U_e\psi+s Z_0U_e X\psi\).
Use \eqref{eq:b4}, \(X^2=I\) and commutation with \(U_e\) to obtain \eqref{eq:b6}. It can be multiplied on the left by any other setting-zero cells, then \(X\) moved past those cells by \eqref{eq:b3}--\eqref{eq:b5}. Flipping the bits in a fixed order, write
\[
 P_{z,u}\psi\simeq k_{z,u}\,(T_x\otimes S_y)P_{0,u}\psi,\qquad
 k_{z,u}=\prod_{i:z_i=1}\frac{u_i-c_i}{s_i},                    \tag{7}\label{eq:b7}
\]
where \(T_x,S_y\) are the ordered products of the respective owner's \(X_i\)'s. They are local unitaries depending only on the corresponding question. In particular the checker signs have been retained in both vectors.

For completeness the normalizations are
\[
 p_{z,u}=\prod_i\frac{1+u_i(-1)^{z_i}c_i}{4}
                 +O_*(\sqrt D).                                 \tag{8}\label{eq:b8}
\]
To see this first forget the checkers. Each \(Z_i\simeq\widehat Z_i\) is mirrored. For an owner sign product on both sides it is useful to justify unbiased owner bits without an independence assumption. Let \(P_z\) denote the product of all owner cells. An owner's \(X_i\) interchanges the two \(i\)-cells to error \eqref{eq:b4} and commutes with all other owner cells to the proved accuracy. Its mirror \(\widehat X_i\) on the other side commutes with the other owner's cells to the same accuracy by \eqref{eq:b5}. It also satisfies \(\widehat X_i^2\simeq I\), by moving the actual \(X_i\) across. Hence
\[
 \|P_z\psi\|^2=\|P_{z\oplus e_i}\psi\|^2+O_*(\sqrt D).
\]
Indeed compare \(X_i P_z\psi\) with \(P_{z\oplus e_i}\widehat X_i\psi\) and move the mirror through that projection before taking the squared norm. Summing over all flips gives \(\|P_z\psi\|^2=2^{-(m+n)}+O_*(\sqrt D)\).

We next compute all the checker signs jointly. Expand \(P_{z,u}\) with owner cells on the left and checker cells on the right. Replace the rightmost checker sign by its owner representative. Move that representative left past the remaining checker signs, all at different positions. Repeat until none remain. The resulting expectation has factors \(Z_{i,z_i}(I+u_i(c_i Z_i+s_i X_i))/2\). Every term containing an \(X_i\) has zero expectation up to the stated error. In fact it changes the owner bit on the right. Inserting the corresponding owner cells on the right reduces to an off-diagonal matrix element of the state on the owner algebra. Such an element is small since the mirror of \(Z_i\) commutes, to the stated accuracy, with the entire owner algebra. More explicitly, for an owner word \(W\),
\[
 \langle Z_i W\rangle_\psi
 \simeq\langle\widehat Z_i W\rangle_\psi
 \simeq\langle W\widehat Z_i\rangle_\psi
 \simeq\langle W Z_i\rangle_\psi.
\]
Together with \eqref{eq:b4}, conjugation by \(Z_i\) changes the sign of each term with its single \(X_i\). This proves \eqref{eq:b8}. The same argument with \(X_i\) in place of \(Z_i\) also proves the owner uniformity directly.

The notation \(\simeq\) on scalar expectations also uses absolute error. The symbol \(O_*\) always denotes an effective rational upper bound in absolute value obtained by the rules of \jump{sec:b2}{Section~2}. In taking a difference of squared norms multiply the vector error by the sum of the norm bounds. In \eqref{eq:b8} one may just expand and commute each word as indicated, sum the absolute coefficient costs and divide by two at a sign reversal.

Use only \(u=+\), the all-plus outcome. Denote the positive rational main term in \eqref{eq:b8} by \(w_z\) at this outcome. Then \(w_z=k_{z,+}^2 w_0\). Define the Bell score
\[
 R=\sum_{xyab}\frac{\pi_{xy}W_{xyab}}{w_{(x,y)}}
       \Pr[(x,y),+,a,b\mid 00].                                 \tag{9}\label{eq:b9}
\]
Every original strategy realizes its score with \(D=0\), by the qubit construction and by playing the original measurements on separate registers according to the owner bits.

Conversely use the state \(P_{0,+}\psi/\sqrt{p_{0,+}}\) if the denominator is positive. On question \(x\) Alice applies \(T_x\) and reads her setting-zero answer, ignoring all sign outputs. Bob does the same with \(S_y\). The answer projections commute with the original joint cell. Therefore \eqref{eq:b7} estimates the winning probability in each cell by the winning probability of this \emph{single} original strategy times \(k_{z,+}^2 p_{0,+}\). This comparison only applies a contraction to \eqref{eq:b7}, and never commutes an answer through a flip. If \(p_{0,+}=0\), use any original strategy and its multiplier is zero.

Writing \(\omega\) for the original game value, we have
\[
                      R\le\omega+C\sqrt D.                      \tag{10}\label{eq:b10}
\]
For instance, if \(C_z\) bounds the error in \eqref{eq:b7} at \(+\) and \(C_0'\) the probability error in \eqref{eq:b8} at the zero cell, take
\[
 C=C_0'/w_0+\sum_z\pi_z(1+|k_{z,+}|)C_z/w_z .
\]
The positive operator giving the winning probability at a question pair is bounded by the identity. This gives the indicated squared-norm estimate even when some cell is empty.

Finally take the rational functional \(R-MD-3/4\), with \(M>4(1+C)^2\). Since \(C\sqrt D-MD\le C^2/(4M)<1/16\), its supremum is at least \(1/4\) in the value-one case and at most \(-3/16\) in the value-at-most-one-half case. Rescaling by a rational coefficient bound gives a uniform-question array \(c\) with \(|c|\le1\) and a computable rational \(0<g\le1\) for which the alternatives are
\[
                         \beta(c)\ge g,\qquad \beta(c)\le-g .    \tag{11}\label{eq:b11}
\]
This proves \jump{th:b7}{Theorem~A}. The use of an exact face without the dimension-independent error argument would not suffice for this conclusion.

\subsection{A second way to compute the penalty}

One can dispense with bookkeeping in \eqref{eq:b3}--\eqref{eq:b8}. Enumerate positive integers \(M\) and finite levels of the moment relaxation for the \emph{signs alone} in parallel. Bound the finitely many squared vector errors in \eqref{eq:b7} and the two signs of the probability error in \eqref{eq:b8} at zero, subject to \(D\le1/M\). Require these errors small enough to lose less than \(1/16\) in \eqref{eq:b9}. Each strict upper bound is testable by real closed field elimination with rational data. This search terminates. Otherwise a subsequence with both parameters tending to infinity would, by a diagonal limit of bounded moments, yield a positive functional on the reflection algebra with \(D=0\) and a surviving error. Left multiplication by each reflection on the quotient by null vectors is isometric, so the cyclic representation is by bounded operators with the stated commutations. The exact proofs above need only commuting parties for the sign identities and rule out that error. Outside \(D\le1/M\) a penalty larger than \(M(1+\max_z 1/w_z)\) suffices. In this alternative computation no moment relaxation is used to estimate the original game's spatial value.

\section{Decoding additive labels by two measurements}\label{sec:b5}

Here is the step which permits \emph{one scalar product variable}. Start with any array in \eqref{eq:b11}. Take four distinct primes, one for each of \(A0,A1,B0,B1\), all larger than the corresponding answer counts. Use distinct residues for answers in each of the four cyclic groups. Put \(G\) equal to their direct product and \(N\) equal to the product of the primes. Identify integers modulo \(N\) with \(G\). For setting \(s\) and answer \(a\), let \(e_{As}(a)\) have that answer residue in slot \(As\) and zero elsewhere, and likewise for \(B\).

Suppose the parties, on uniform independent settings \(s,t\), output tags \(\alpha,\gamma\in G\). Call a pair correct if
\[
                    \alpha+\gamma=e_{As}(a)+e_{Bt}(b)            \tag{12}\label{eq:b12}
\]
for some legal answers. Its decoded reward is \(c_{stab}\). This joint decoding is allowed to see both tags. On bad pairs assign any reward in \([-1,1]\). If the failure probability is at most \(\varepsilon\le1\), the expectation of this joint reward is at most
\[
                         \beta(c)+64\sqrt{\varepsilon}.          \tag{13}\label{eq:b13}
\]

\par\noindent\textit{Proof.}\enspace
Dilate locally to projective measurements as before. On Alice define \(U_s\) to be the joint outcome of the two \emph{Bob slots} of her tag. On Bob define \(V_t\) to be the joint outcome of the two \emph{Alice slots} of his tag. Use the same symbols with an argument for their projections. For either component \(Bj\) of \(U_s\), on setting \(t=1-j\) Bob can predict it by the negative of the corresponding slot of his own tag, by \eqref{eq:b12}. The mismatch probability at each fixed pair of settings is at most \(4\varepsilon\). Hence the two lists of projected state vectors, indexed by this component, have Hilbert direct-sum distance at most \(\sqrt{8\varepsilon}\). This follows by expanding the squares for commuting projective measurements. The predictor is the same for both \(s\).

In the list \(U_s^0(u_0)U_s^1(u_1)\psi\) replace the second component by its predictor on Bob, commute it left, then replace the first by its predictor. The sum-of-squares distance for each replacement stays the same because the other list is a projective resolution of the identity. The final ordered product of predictors is independent of \(s\). The two predictors need not commute. It follows that
\[
 \left(\sum_u\|(U_s(u)-U_0(u))\psi\|^2\right)^{1/2}
                        \le4\sqrt{8\varepsilon}.
\]
The same holds for \(V_t\). Opposite-party commutation and another triangle inequality give
\[
 \left(\sum_{u,v}\|(U_s(u)V_t(v)-U_0(u)V_0(v))\psi\|^2\right)^{1/2}
                        \le8\sqrt{8\varepsilon}.                \tag{14}\label{eq:b14}
\]

Use the shared ensemble of unnormalized states \(U_0(u)V_0(v)\psi\), with both classical labels available on both sides. On the actual settings measure the original tags. Alice adds the \(As\) component of \(v\) to her local slot \(As\), and Bob adds the \(Bt\) component of \(u\) to his. Use fixed legal defaults for unused residues. This is a spatial strategy. With the vectors \(U_s(u)V_t(v)\psi\) in place of this ensemble, the score agrees with joint decoding on every correct event, since the two projections are coarse outcomes of the actual measurements. The replacement changes the score by at most twice \eqref{eq:b14}, by Cauchy--Schwarz and the unit norm of each entire list. Bad events cost at most \(2\varepsilon\). This proves \eqref{eq:b13}. \(\square\)

\section{A rational continuous function of the product}\label{sec:b6}

Let \(a_0=1,a_1=3,\ b_0=1/2,b_1=7/2\) be the endpoints. The four products \(a_s b_t\) are distinct. Denote the uniform-centre supremum of a payoff \(H(xy)\) by \(\theta(H)\). More precisely the local POVMs \(E,F\) on \(I,J\) have first moments \(2I_{\rm op}\) on each side, and the payoff is integrated against \(E\otimes F\) and tested in a unit vector. The symbol \(I_{\rm op}\) here denotes the identity operator.

For any such centred law on scalar outcomes \((x,y)\),
\[
 C_*=\frac{125}{4},\qquad
 C_*-\mathbb E(xy)^2
 =\mathbb E[(x-1)(3-x)y^2]+5\mathbb E[(y-1/2)(7/2-y)]\ge0.     \tag{15}\label{eq:b15}
\]
Indeed the first moment on Alice's side is fixed even against any function of Bob's outcome, and conversely. Use \(x^2=4x-3-(x-1)(3-x)\) and its counterpart for \(y\).

The following choices are effective. Take \(0<\eta<(g/256)^2\) rational. Choose rational \(L,M\ge2\) and \(0<\zeta<1/4\) with
\[
                      2/L+512/M+\zeta<\eta.                    \tag{16}\label{eq:b16}
\]
Let \(q>1\) be rational sufficiently close to one. Lift each answer code \(e_{As}(a)\) to its unique integer representative \(k_{sa}\) in \([0,N-1]\) for \(s=0\), and in \([-N+1,0]\) for \(s=1\). Define \(\ell_{tb}\) the same way for Bob. The scalar input knots are
\[
                      x_{sa}=a_s q^{k_{sa}},\qquad
                      y_{tb}=b_t q^{\ell_{tb}}.
\]
They lie inside the prescribed intervals for \(q\) close enough. The products in a fixed cell are distinct by reduction modulo \(N\). Across cells they are separated by the endpoint products. Require all products to lie within \(1/16\) of their own endpoint product and each individual knot within \(\rho\) of its endpoint, with \(0<\rho<1/8\) and
\[
                    (1000M+10L+10)\rho<g/8.                    \tag{17}\label{eq:b17}
\]
Further decreasing \(q-1\) is harmless.

Take a rational piecewise linear \(P\) on the product interval with value \(c_{stab}\) at the indicated products and value \(-L\) outside disjoint small intervals around them. Interpolate linearly down to \(-L\), using one-sided intervals at endpoints. The intervals lie within \(1/8\) of the corresponding endpoint product and satisfy
\[
              \left|\log_q\!\left(\frac{z}{x_{sa}y_{tb}}\right)\right|
                    <\zeta
\]
on their support above \(-L\). Rational widths suffice, since \(\zeta\) is rational and comparison after clearing powers is effective. Define
\[
                       H(z)=P(z)+M(z^2-C_*).                    \tag{18}\label{eq:b18}
\]
We claim
\[
 \beta(c)\ge g\ \Longrightarrow\ \theta(H)\ge 3g/4,\qquad
 \beta(c)\le-g\ \Longrightarrow\ \theta(H)\le-g/2.              \tag{19}\label{eq:b19}
\]

For the lower bound use half of each setting's POVM on the corresponding knots. The resulting first moment on either side differs from \(2I_{\rm op}\) by at most \(\rho\) in norm. Multiply this POVM by \(1-\rho\) and put the remaining mass at the two endpoints so as to restore the centre. This is possible by operator linear interpolation since both half-lengths are at least one. Before repair the expectation of \(P\) is the Bell score and that of \(z^2\) differs from \(C_*\) by at most \(150\rho\), by the endpoint derivative bounds. The two repairs affect weight at most \(2\rho\), with \(\|H\|_\infty\le L+120M\). Thus \eqref{eq:b17} suffices even for a sequence approaching the supremum.

For the upper bound suppose a centred strategy gives expectation greater than \(-g/2\). Equations \eqref{eq:b15} and \eqref{eq:b18} imply
\[
 C_*-\mathbb E(xy)^2\le 2/M,\qquad
                 \Pr(P(xy)=-L)\le2/L .
\]
Randomly assign \(x\) to its two endpoints with the affine barycentric probabilities of \(x\). Do this independently on Bob's side. As operators the mass on each setting is exactly half the identity, so doubling the local split effects gives actual POVMs for uniform independent settings. The expectation of \(|x-a_s|\) in this splitting is \(\mathbb E(x-1)(3-x)\), and the other distance has expectation \((2/3)\mathbb E(y-1/2)(7/2-y)\). By \eqref{eq:b15} the probability that either distance exceeds \(1/32\) is at most \(512/M\). Otherwise \(xy\) is within \( (7/2+3)/32\) of \(a_s b_t\). Any spike present is in this very cell, since distinct endpoint products differ by at least one.

Use independent shared randomness in the form of a common \(R\) uniform on \([0,1]\), independent of the state and questions. Alice and Bob report the residues modulo \(N\) of
\[
     \operatorname{round}\big(\log_q(x/a_s)+R\big),\qquad
     \operatorname{round}\big(\log_q(y/b_t)-R\big)
\]
respectively, with nearest-integer rounding. If the sum before rounding is within \(\zeta\) of an integer \(k\), the sum after rounding equals \(k\) except on a set of shifts of length at most \(\zeta\). This follows by taking the first rounding error uniform modulo one. Thus one fixed shift works with total exceptional probability at most \eqref{eq:b16}, including the wrong-cell and outside events. On the good events \eqref{eq:b12} holds with the spike's answers. On them \(P(xy)\le c_{stab}\). Elsewhere \(P\le1\). Consequently by \eqref{eq:b13}
\[
      \mathbb E H\le\mathbb E P
            \le\beta(c)+64\sqrt\eta+2\eta .
\]
This contradicts \(\beta(c)\le-g\). The extra \(2\eta\) permits a valid but incorrectly decoded spike on an exceptional event. This proves \eqref{eq:b19}. All postprocessings used in the upper bound have finite output and apply equally to continuous spectral measures.

\section{From the centre to the actual polynomial comparison}\label{sec:b7}

Approximate \eqref{eq:b18} uniformly to error \(<g/8\) by a rational polynomial \(p\), for instance by Bernstein polynomials after affine rescaling. A rational Lipschitz bound times the product-interval length divided by \(2\sqrt n\) bounds the error at degree \(n\). Thus the two alternatives imply respectively \(\theta(p)\ge5g/8\) and \(\theta(p)\le-3g/8\). Put \(B\ge1+\|p\|_\infty\) rational.

We spell out the centring estimate used below. For a local POVM of mean \(A\) on \([2-r,2+r]\) put
\[
 W=|A-2I_{\rm op}|/r,\quad S=(I_{\rm op}+W)^{-1/2}.
\]
Compress all effects on both sides by \(S\), adding endpoint effects
\(S(A-2I_{\rm op})_+S/r\) at the left and \(S(2I_{\rm op}-A)_+S/r\) at the right. This is a centred POVM. On any fixed joint test vector \(\xi\), the bulk change in expectation of a payoff bounded by \(B\) costs at most \(2B\|(I_{\rm op}-S)\xi\|\). The endpoint terms cost at most \(B\langle I_{\rm op}-S^2\rangle_\xi\). Both functional calculus differences are bounded by \(W\). Since \(r\ge1\), repairing the two sides gives
\[
 \langle H_p\rangle_\xi\le\theta(p)+5B\sqrt Q,\qquad
 Q=\|(A-2I_{\rm op})\xi\|^2+\|(A'-2I_{\rm op})\xi\|^2,
\]
where \(H_p\) is the source operator for \(p(xy)\), local operators are ampliated, and \(A'\) is the other mean. This bound uses only the product of local POVMs. Its proof works for spatial infinite-dimensional outputs as well.

Set \(h=1+\tau p\), with rational
\[
                  0<\tau\le\min\{1/(2B),\,g/(100B^2)\}.
\]
The left side of \eqref{eq:b1} has expectation at least \(1+Q\). If \(\beta(c)\le-g\), the deficit is therefore at least
\[
 Q+3\tau g/8-5\tau B\sqrt Q
 \ge 3\tau g/8-25\tau^2 B^2/4\ge\tau g/4 .
\]
If \(\beta(c)\ge g\), the finite centred construction gives a vector of deficit at most \(-\tau g/4\). A finite POVM is realized on a diagonal algebra by its effects and extended to a full matrix algebra by diagonal expectation, or equivalently by isometric compression after representing the spectral projections. Conversely restriction of a positive map to a single spectral algebra gives the POVM used above. In spatial Hilbert spaces the spectral measures here may also be obtained by representing the restriction to continuous functions through its positive operator-valued measure. The no-instance bound for finite Bell strategies holds on spatial strategies by approximation of the state by a finite Schmidt sum and compression of the effects. This proves \jump{th:b9}{Theorem~B} with \(\delta=\tau g/4\). Decreasing \(\tau\) enforces any finite list of the stated proximity requirements.

A computable bound even just on the Schmidt rank of witnesses would decide the promise. Indeed compressing local outputs to the Schmidt supports preserves the source expectation. It can only decrease the terminal expression, since compression decreases the square relative to compressing the square, and the tensor factors are positive. On bounded output dimensions the finitely many POVM moments up to \(\max(1,\deg h)\) have finite atomic realizations of computably bounded size by ordinary real Carathéodory, applied to scalar points times rank-one matrix projections after trace normalization. The resulting bounded matrix test is semialgebraic. A computable witness bound would therefore contradict \jump{th:b7}{Theorem~A} and the game reduction. The non-enumerability conclusion follows because a validity certificate search would enumerate nonhalting on the reduced family. Strict failure itself has a finite witness and is semidecidable.

\section{Fixed-size correlations and a fixed grid}\label{sec:b8}

The two-setting reduction retains entire correlation sets. This gives a second conclusion which does not require increasing the number of answers from instance to instance.

Let \(C_q,C_{qs},C_{qa},C_{qc}\) denote respectively the finite-dimensional spatial, arbitrary spatial, closure of finite-dimensional spatial, and commuting-operator correlation sets. Use the projective convention for \(C_{qc}\). For arbitrary fixed finite question and answer sets, pad the questions by repetition to powers of two. In each of these models the original correlation set is a linear image of the \(D=0\) part of a two-setting correlation set. More strongly, there is an explicit rational affine embedding \(J\) of no-signalling tables and a rational linear left inverse \(B\) such that
\[
        P\in C_t\quad\Longleftrightarrow\quad J(P)\in C_t
          \qquad (t=q,qs,qa,qc),                               \tag{20}\label{eq:b20}
\]
with the appropriate scenarios on the two sides.

Indeed \(J(P)\) is the honest sign strategy of \jump{sec:b2}{Section~2}, using \(P\) on the owner bits whenever both answers are read. When only one answer is read use its marginal. With neither answer, just use the sign distribution. At a position the probability of two signs \(u,v\) is \((1+uv\lambda)/4\) with \(\lambda\) one of \(c_i,d_i,s_i,-t_i\) according to the two settings in owner order. Multiply across positions. These coefficients are rational. The map \(B\) reads the \(00\) entries at the specified owner bits and all checker signs plus, dividing by \(w_z\), and forgets padding. Thus \(BJ(P)=P\).

For the converse, the state and measurements in \jump{sec:b4}{Section~4} recover every entry of \(B\) simultaneously when \(D=0\), by setting the original score to the indicator of a single answer pair at a single question pair. The state and measurements there do not depend on this choice. In \(C_{qa}\) take a sequence of finite realizations and use \eqref{eq:b7}--\eqref{eq:b8}, for which \(D\to0\). The extracted tables converge to \(B\) of the limiting table. For \(C_{qc}\) the same extraction acts in the common Hilbert space, with each answer measurement conjugated by unitaries of its own algebra. These still commute across parties. The forward construction just adds finite qubit pairs and controls the original measurements by the owner outcomes. This proves \eqref{eq:b20}, as well as the claim about the image of the face. The use of projective measurements in the spatial cases costs only the usual local dilation.

\renewcommand{\statementname}{Corollary~C}\begin{statement}\phantomsection\label{th:b296}
For some fixed finite answer count, exact membership of real algebraic tables of the two-setting bipartite scenario is undecidable in each of \(C_{qa}\) and \(C_{qc}\).
\end{statement}
\begin{proof}
Apply the preceding equivalence to each fixed scenario of Fu, Miller and Slofstra~\cite[Theorem 1.1]{FMS}. Check the no-signalling constraints first and pad smaller answer lists by unused outputs. The encoding is rational, so the table stays algebraic. This argument concerns exact membership. The positive gap in Theorem~A uses growing answer alphabets.
\end{proof}

In particular the centred two-setting Bell coefficient cone for one fixed number of answers has no semialgebraic description over the real algebraic numbers. Otherwise its polar slice, the closed convex set of quantum-approximate tables, would be decidable on algebraic data by quantifier elimination. Here the cone consists of arrays nonpositive on the set. Its polar is the closed conic hull of the compact normalized tables, and imposing the probability normalization recovers the set.

Here is the associated fixed-grid statement. Take rational knots of both signs on each copy of \([-1,1]\), with the endpoints included and zero omitted. Use one knot per answer on either side of zero. Interpolate the values
\[
       h(x_{sa},y_{tb})=|x_{sa}y_{tb}|c_{satb}
\]
bilinearly on rectangles. For a knot measurement \(E\) of mean zero, the sums of \(|x_{sa}|E_{sa}\) over either sign agree, say with \(D\). Their sum is bounded below by the smallest absolute knot times the identity. Congruence by \(D^{-1/2}\) gives two POVMs. Conversely, given two POVMs, divide each effect by its absolute knot and normalize their total by congruence. Repeating on the other side identifies nonpositivity on all centred measurements with nonpositivity of the Bell array. Linear interpolation of each spectral measurement preserves the mean and the joint payoff.

In this finite space take the closed tangent cone at \(1\) to the feasible joint source payoffs for terminal functions \(1+x^2,1+y^2\). Centred tests force the preceding nonpositivity. Conversely subtract a constant \(\eta>0\) from a direction with this property. By the centring estimate of \jump{sec:b7}{Section~7}, a unit vector whose two local means have sufficiently small norms on that vector has strictly negative expectation for the perturbed direction. For every remaining vector the terminal surplus has a uniform positive lower bound, so a sufficiently small positive multiple of the direction is feasible. Let \(\eta\downarrow0\). The invertible rational diagonal change of coefficients therefore transfers the failure of semialgebraicity to this closed tangent cone.

Two further distinctions survive with two settings. The nonspatial limit in Slofstra, \emph{The set of quantum correlations is not closed}~\cite{Slo} gives a table in \(C_{qa}\setminus C_{qs}\) after \eqref{eq:b20}. Applying \eqref{eq:b20} to the spatial non-finite-dimensional three-question binary example reported in Douglas~\cite{Dou} gives a table in \(C_{qs}\setminus C_q\) with at most \(2^4\cdot2=32\) answers per setting. This last numerical consequence uses the cited preprint only. None of the other proofs relies on that example.

The fixed-alphabet result concerns membership on algebraic input. The positive-gap reduction for polynomial comparison allows the answer count and polynomial degree to grow. In particular it leaves the case of at most two knots on each side of each centre untouched.

\end{document}